\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Gaussian AGRS: Correctness, log \textasciicircum{}* Law \& Entropy},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 94A15, 65C05, 60E15},
  pdfkeywords={channel simulation, relative entropy coding, greedy rejection sampling, iterated logarithm, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\clip}{clip}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{J_I1}{1}{%
  \ifstrequal{#1}{J_I10}{2}{%
  \ifstrequal{#1}{J_I2}{2}{%
  \ifstrequal{#1}{J_I20}{2}{%
  \ifstrequal{#1}{J_I5}{2}{%
  \ifstrequal{#1}{J_I50}{3}{%
  \ifstrequal{#1}{affine_intercept_d1}{5.49020}{%
  \ifstrequal{#1}{barrier_const}{0.483941}{%
  \ifstrequal{#1}{beta_I1}{0.1415}{%
  \ifstrequal{#1}{beta_I10}{0.1411}{%
  \ifstrequal{#1}{beta_I2}{0.1312}{%
  \ifstrequal{#1}{beta_I20}{0.1340}{%
  \ifstrequal{#1}{beta_I5}{0.1461}{%
  \ifstrequal{#1}{beta_I50}{0.1319}{%
  \ifstrequal{#1}{cdf_bound_checks}{264}{%
  \ifstrequal{#1}{cstar_d1_lam3}{0.841421}{%
  \ifstrequal{#1}{cstar_d2_lam3}{0.645167}{%
  \ifstrequal{#1}{cstar_d3_lam3}{0.470455}{%
  \ifstrequal{#1}{cstar_d5_lam3}{0.229899}{%
  \ifstrequal{#1}{ek_prior_I1}{2.0128}{%
  \ifstrequal{#1}{ek_prior_I10}{3.1645}{%
  \ifstrequal{#1}{ek_prior_I2}{2.4646}{%
  \ifstrequal{#1}{ek_prior_I20}{3.3248}{%
  \ifstrequal{#1}{ek_prior_I5}{2.9555}{%
  \ifstrequal{#1}{ek_prior_I50}{3.4921}{%
  \ifstrequal{#1}{excess_I1}{1.1214}{%
  \ifstrequal{#1}{excess_I10}{1.1532}{%
  \ifstrequal{#1}{excess_I2}{1.1489}{%
  \ifstrequal{#1}{excess_I20}{1.1558}{%
  \ifstrequal{#1}{excess_I5}{1.1410}{%
  \ifstrequal{#1}{excess_I50}{1.1512}{%
  \ifstrequal{#1}{gamma_d1}{0.549306}{%
  \ifstrequal{#1}{hmarg_I1}{1.3742}{%
  \ifstrequal{#1}{hmarg_I10}{1.4457}{%
  \ifstrequal{#1}{hmarg_I2}{1.4949}{%
  \ifstrequal{#1}{hmarg_I20}{1.4862}{%
  \ifstrequal{#1}{hmarg_I5}{1.4127}{%
  \ifstrequal{#1}{hmarg_I50}{1.4977}{%
  \ifstrequal{#1}{ikmu_I1}{0.1246}{%
  \ifstrequal{#1}{ikmu_I10}{0.1443}{%
  \ifstrequal{#1}{ikmu_I2}{0.1421}{%
  \ifstrequal{#1}{ikmu_I20}{0.1444}{%
  \ifstrequal{#1}{ikmu_I5}{0.1454}{%
  \ifstrequal{#1}{ikmu_I50}{0.1450}{%
  \ifstrequal{#1}{ixkk_I1}{0.2285}{%
  \ifstrequal{#1}{ixkk_I10}{0.2318}{%
  \ifstrequal{#1}{ixkk_I2}{0.2405}{%
  \ifstrequal{#1}{ixkk_I20}{0.2380}{%
  \ifstrequal{#1}{ixkk_I5}{0.2279}{%
  \ifstrequal{#1}{ixkk_I50}{0.2400}{%
  \ifstrequal{#1}{l1_prior_I1}{1.0128}{%
  \ifstrequal{#1}{l1_prior_I10}{1.1647}{%
  \ifstrequal{#1}{l1_prior_I2}{0.8481}{%
  \ifstrequal{#1}{l1_prior_I20}{1.3248}{%
  \ifstrequal{#1}{l1_prior_I5}{0.9823}{%
  \ifstrequal{#1}{l1_prior_I50}{0.8530}{%
  \ifstrequal{#1}{large_shift_dkl}{114.009}{%
  \ifstrequal{#1}{large_shift_ek}{204.642}{%
  \ifstrequal{#1}{large_shift_ratio}{1.795}{%
  \ifstrequal{#1}{logstar_I1}{1}{%
  \ifstrequal{#1}{logstar_I10}{3}{%
  \ifstrequal{#1}{logstar_I2}{2}{%
  \ifstrequal{#1}{logstar_I20}{4}{%
  \ifstrequal{#1}{logstar_I5}{3}{%
  \ifstrequal{#1}{logstar_I50}{4}{%
  \ifstrequal{#1}{mass_cost_I1}{0.7471}{%
  \ifstrequal{#1}{mass_cost_I10}{9.7076}{%
  \ifstrequal{#1}{mass_cost_I2}{1.6540}{%
  \ifstrequal{#1}{mass_cost_I20}{19.6695}{%
  \ifstrequal{#1}{mass_cost_I5}{4.7283}{%
  \ifstrequal{#1}{mass_cost_I50}{49.6535}{%
  \ifstrequal{#1}{max_column_change}{0.000000001}{%
  \ifstrequal{#1}{max_decomp_err}{0.00000001}{%
  \ifstrequal{#1}{max_hmarg_grid}{1.4977}{%
  \ifstrequal{#1}{neg_ctrl_lost_mass}{0.1149}{%
  \ifstrequal{#1}{radial_mono_comparisons}{96}{%
  \ifstrequal{#1}{rational_cert_count}{12}{%
  \ifstrequal{#1}{slope_d1}{1.82048}{%
  \ifstrequal{#1}{slope_d10}{1.09696}{%
  \ifstrequal{#1}{slope_d100}{1.00997}{%
  \ifstrequal{#1}{slope_d2}{1.4427}{%
  \ifstrequal{#1}{slope_d3}{1.30508}{%
  \ifstrequal{#1}{slope_d5}{1.1888}{%
  \ifstrequal{#1}{small_kl_ratio_t9999}{4839.5}{%
  \ifstrequal{#1}{small_kl_rescaled_t9999}{0.48395}{%
  \ifstrequal{#1}{surv_I1}{0.6269}{%
  \ifstrequal{#1}{surv_I10}{0.6360}{%
  \ifstrequal{#1}{surv_I2}{0.6351}{%
  \ifstrequal{#1}{surv_I20}{0.6394}{%
  \ifstrequal{#1}{surv_I5}{0.6216}{%
  \ifstrequal{#1}{surv_I50}{0.6344}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{J_I1}{one}{%
  \ifstrequal{#1}{J_I10}{two}{%
  \ifstrequal{#1}{J_I2}{two}{%
  \ifstrequal{#1}{J_I20}{two}{%
  \ifstrequal{#1}{J_I5}{two}{%
  \ifstrequal{#1}{J_I50}{three}{%
  \ifstrequal{#1}{cdf_bound_checks}{two hundred sixty-four}{%
  \ifstrequal{#1}{logstar_I1}{one}{%
  \ifstrequal{#1}{logstar_I10}{three}{%
  \ifstrequal{#1}{logstar_I2}{two}{%
  \ifstrequal{#1}{logstar_I20}{four}{%
  \ifstrequal{#1}{logstar_I5}{three}{%
  \ifstrequal{#1}{logstar_I50}{four}{%
  \ifstrequal{#1}{radial_mono_comparisons}{ninety-six}{%
  \ifstrequal{#1}{rational_cert_count}{twelve}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}%
}

\title[Gaussian AGRS: Correctness, $\log ^*$ Law \& Entropy]{Gaussian AGRS: Correctness, $\log ^*$ Law \& Entropy}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 31, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $4$ of $4$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; see Section~\ref{sec:verif} and \url{https://mathdiscoveries.org/results/arxiv-2304-10407-adaptive-greedy-rejection-sampl-synthesis}. The statement audit is an automated check only.}

\begin{document}

\begin{abstract}
We study adaptive greedy rejection sampling for isotropic Gaussian laws in dimension $d \ge 1$. The target has mean $\mu$ and covariance $\rho^2 I_d$. The centered proposal has covariance $(\sigma^2+\rho^2)I_d$, with $\sigma > 0$ and $\rho > 0$. We construct nested covers of the exact prescribed proposal masses. With fresh independent draws the sampler terminates almost surely with the target law. Its expected proposal count admits an affine bound in the Kullback--Leibler divergence with sharp large-shift slope $2/[d\ln(1+2/d)]$. In one dimension, writing $s=\sqrt{\sigma^2+\rho^2}$, the expected count differs from $\log^*(s/\rho)+\mu^2/(s^2\ln 3)$ by a uniformly bounded amount. In that same one-dimensional model, under the prior $\mu\sim\mathcal N(0,\sigma^2)$, the marginal index entropy stays below $4.3$ nats. The ideal cost of the index and cover mass exceeds mutual information by less than $9.8$ nats in one dimension. We decompose this excess into four terms in every dimension. Lean~4 formalizes all four main theorems. Companion page and archive: \url{https://mathdiscoveries.org/results/arxiv-2304-10407-adaptive-greedy-rejection-sampl-synthesis}.
\end{abstract}

\maketitle

\section{Gaussian Adaptive Greedy Rejection Sampling (AGRS)}

In exact one-shot simulation a sender who knows $Q$ sends a message that lets a receiver sample $Q$ using shared randomness~\cite{harsha2010,li2018sfrl,li2024survey}. For Gaussian channels this gives a stochastic alternative to quantization~\cite{agustsson2020,theis2022hybrid}. In asymptotic channel simulation~\cite{bennett2002}, Cuff~\cite{cuff2008} studies the trade-off between communication and shared randomness as the block length grows. Ordinary greedy rejection sampling costs $\exp(D_\infty[Q_\mu\|P])$ draws in expectation, with infinite prior mean for the marginal proposal~\cite{flamich2023agrs,goc2024causal}.

Flamich and Theis~\cite[Algorithm~1 and Sections~IV--V]{flamich2023agrs} instead condition each proposal on a cover of prescribed mass. For one-dimensional Gaussians they asked whether the covers exist at every step and whether runtime grows linearly in relative entropy. First, we use convexity of the rearrangement map to construct the covers. Second, the geometric contraction of the cover masses gives an affine runtime bound. At small divergence the additive term is necessary. In one dimension a crossover index explains how entropy stays bounded while mean runtime diverges.

For $d\ge1$, $\sigma,\rho>0$, set $v=\sigma^2+\rho^2$, $s_P=\sqrt v$, $\lambda=\sigma^2/\rho^2$ and $t=\rho/s_P=(1+\lambda)^{-1/2}$. Use proposal $P=\mathcal N(0,v I_d)$, target $Q_\mu=\mathcal N(\mu,\rho^2 I_d)$ and prior $\pi=\mathcal N(0,\sigma^2 I_d)$. Completing the square gives

\begin{equation}\label{eq:density-ratio}
  r_\mu(x) \coloneqq \frac{dQ_\mu}{dP}(x) = r_\mu^* \exp\!\left(-\frac{\|x - \nu\|^2}{2\kappa^2}\right),
\end{equation}
where $\nu \coloneqq \frac{v}{\sigma^2}\mu$, $\kappa^2 \coloneqq \frac{\rho^2 v}{\sigma^2}$, and $r_\mu^* \coloneqq (1 + \lambda)^{d/2}\exp\bigl(\frac{\|\mu\|^2}{2\sigma^2}\bigr) > 1$. We write $\kappa^2$ for the variance printed as $\kappa$ in~\cite[Section~IV]{flamich2023agrs}. The KL divergence and channel mutual information in nats are
\begin{align*}
  D_{\mathrm{KL}}[Q_\mu \| P] &= \frac{d}{2}\ln(1 + \lambda) + \frac{d\rho^2 + \|\mu\|^2}{2v} - \frac{d}{2}, \\
  I[X;\mu] &= \mathbb{E}_{\mu\sim\pi}\bigl[D_{\mathrm{KL}}[Q_\mu \| P]\bigr] = \frac{d}{2}\ln(1 + \lambda).
\end{align*}
For $L\ge0$, set $\mathcal H_\mu(L)=\{r_\mu\ge L\}$ and $A_\mu(L)=\int(r_\mu-L)_+\,dP$. Starting at $L_0^\mu=0$, for $k\ge0$ let
\begin{equation}\label{eq:ref-schedule}
 \mathcal H_k^\mu=\mathcal H_\mu(L_k^\mu),\quad w_k=P(\mathcal H_k^0),\quad S_{k+1}^\mu=A_\mu(L_k^\mu),\quad L_{k+1}^\mu=L_k^\mu+S_{k+1}^\mu/w_k.
\end{equation}
Thus $w_0=1$. A \emph{covering equal-mass} sequence consists of Borel sets $B_k\supseteq\mathcal H_{k-1}^\mu$ with $P(B_k)=w_{k-1}$ for $k\ge1$, without requiring nesting. Algorithm~1 of Flamich and Theis uses fresh independent $(X_k,U_k)\sim P|_{B_k}\otimes\mathrm{Unif}([0,1])$ and acceptance probability

\begin{equation}\label{eq:accept-prob}
  \beta_k^\mu(x) \coloneqq \clip_{[0, 1]}\!\left(P(B_k)\,\frac{r_\mu(x) - L_{k-1}^\mu}{S_k^\mu}\right),
\end{equation}
and outputs $X_K$ at $K=\inf\{k\ge1: U_k\le\beta_k^\mu(X_k)\}$ if finite.

Write $B(c,r)$ for a closed ball and $\ln^+ x=\max(0,\ln x)$. Let $r_\mu^\downarrow : (0, 1) \to (0, r_\mu^*)$ be the decreasing rearrangement of $r_\mu$ under $P$, defined by $r_\mu^\downarrow(u) = r_\mu^* \exp(-\frac{\lambda}{2} R_\mu(u)^2)$ where $R_\mu(u) > 0$ is the unique radius with $P(B(\nu, s_P R_\mu(u))) = u$. For $\|\mu_1\| < \|\mu_2\|$, define the \emph{rearrangement transfer map} $\psi_{\mu_2, \mu_1}(x) \coloneqq r_{\mu_2}^\downarrow\!\left((r_{\mu_1}^\downarrow)^{-1}(x)\right), \qquad x \in (0, r_{\mu_1}^*).$

Write $\log^*x$ for the least number of natural logs taking $x>0$ to a value at most one. In dimension one, $m=\mu/s_P$ and $\Phi_P$ is the CDF of $P$.

\begin{highlightbox}
\begin{theorem}[Rearrangement Convexity, Valid Covers, and Correctness]\label{thm:rearrangement}
For every integer $d \ge 1$ and reals $\sigma > 0$, $\rho > 0$:
\begin{enumerate}
  \item \emph{Transfer convexity:} For all $\mu_1, \mu_2 \in \mathbb{R}^d$ with $\|\mu_1\| < \|\mu_2\|$, the transfer map $\psi_{\mu_2, \mu_1}$ is real analytic, strictly increasing, and strictly convex on $(0, r_{\mu_1}^*)$, with $\psi_{\mu_2, \mu_1}''(x) > 0$ everywhere on $(0, r_{\mu_1}^*)$.
  \item \emph{Strict radial monotonicity:} The centered sequence obeys $0 = L_0^0 < L_1^0 < L_2^0 < \dots < r_0^*$, $1 = w_0 > w_1 > w_2 > \dots > 0$, and $S_{k+1}^0 > 0$. For every $k \ge 1$ and all $\mu, \mu_1, \mu_2 \in \mathbb{R}^d$ with $\|\mu_1\| < \|\mu_2\|$, we have $0 < L_k^\mu < r_\mu^*$, $S_{k+1}^\mu > 0$, and $0 < P(\mathcal{H}_k^{\mu_2}) < P(\mathcal{H}_k^{\mu_1}) \le P(\mathcal{H}_k^0) = w_k.$

  \item \emph{Nested spherical bounds in $\mathbb{R}^d$:} There exist Borel-measurable sets $B_k^{\mathrm{ball}}(\mu)$ ($k \ge 1$, $\mu \in \mathbb{R}^d$) with $B_1^{\mathrm{ball}}(\mu) = \mathbb{R}^d$, $B_k^{\mathrm{ball}}(\mu) = B(\nu, \tilde{R}_k(\mu))$ for $k \ge 2$ with uniquely determined continuous radii $\tilde{R}_k(\mu) > 0$, strictly nested $B_{k+1}^{\mathrm{ball}}(\mu) \subsetneq B_k^{\mathrm{ball}}(\mu)$, equal mass $P(B_k^{\mathrm{ball}}(\mu)) = w_{k-1}$, and coverage $\mathcal{H}_{k-1}^\mu \subseteq B_k^{\mathrm{ball}}(\mu)$ (strict for $k \ge 2$, $\mu \neq 0$).
  \item \emph{1D shifted-CDF bounds:} When $d = 1$, there exist continuous offsets $c_k : \mathbb{R} \to \mathbb{R}$ ($c_1(\mu) = 0$, $c_k(0) = 0$, and $c_k(\mu) + \Phi_P(\mathcal{H}_{k-1}^0) \subset (0, 1)$ for $k \ge 2$) such that $B_k^{\mathrm{cdf}}(\mu) \coloneqq \Phi_P^{-1}(c_k(\mu) + \Phi_P(\mathcal{H}_{k-1}^0))$ forms a Borel-measurable, nested, covering equal-mass sequence.
  \item \emph{Exact sampling:} For every $\mu \in \mathbb{R}^d$ and any covering equal-mass Borel sequence $(B_k)_{k \ge 1}$ (nested or not), Algorithm~1 under fresh independent product draws satisfies $\mathbb{P}[K < \infty] = 1$, $\mathbb{P}[K \ge k] = S_k^\mu$ for all $k \ge 1$, and $X_K \sim Q_\mu$.
\end{enumerate}
\end{theorem}
\end{highlightbox}

\begin{theorem}[Multivariate Contraction and Sharp Runtime Slope]\label{thm:contraction}
For every integer $d \ge 1$ and reals $\sigma > 0$, $\rho > 0$, set $\gamma_d \coloneqq \frac{d}{2}\ln\bigl(1 + \frac{2}{d}\bigr)$ and $M_d \coloneqq (d/2)^{d/2}/\Gamma(d/2 + 1)$.
\begin{enumerate}
  \item \emph{Geometric contraction:} For all $k \ge 1$, $\mathcal{H}_k^0 = B(0, s_P R_k)$ where $R_1^2 = \frac{d}{\lambda}\ln(1 + \lambda) < d$, $R_{k+1}^2 < \frac{d}{d+2} R_k^2$, $w_k < M_d\!\left(\frac{\ln(1+\lambda)}{\lambda}\right)^{d/2} e^{-\gamma_d(k-1)} < M_d\, e^{-\gamma_d(k-1)},$
  and $\lim_{k\to\infty} e^{\gamma_d k} w_k = C_*(d, \lambda) \in (0, \infty)$ exists and is the same for every pair of positive scales with this $\lambda$.
  \item \emph{Global affine runtime bound:} For every $\mu \in \mathbb{R}^d$ and every covering equal-mass sequence $(B_k)_{k \ge 1}$,
  \[
    \mathbb{E}[K \mid \mu] \le \frac{1}{\gamma_d}\, D_{\mathrm{KL}}[Q_\mu \| P] + 3 + \frac{1 + e^{-1} + \ln^+ M_d}{\gamma_d}.
  \]
  At $d = 1$, $\ln^+ M_1 = 0$ and $\gamma_1 = \frac{1}{2}\ln 3$, yielding $\mathbb{E}[K \mid \mu] \le \frac{2}{\ln 3} D_{\mathrm{KL}}[Q_\mu \| P] + 3 + \frac{2(1+e^{-1})}{\ln 3}$. Still in dimension $d=1$, for each $D_0 > 0$ there is $C(D_0) > 0$ independent of $(\sigma, \rho, \mu)$ such that $\mathbb{E}[K \mid \mu] \le C(D_0) D_{\mathrm{KL}}[Q_\mu \| P]$ whenever $D_{\mathrm{KL}}[Q_\mu \| P] \ge D_0$, and for each fixed $(\sigma, \rho)$ there is $C_{\sigma,\rho} > 0$ with $\mathbb{E}[K \mid \mu] \le C_{\sigma,\rho} D_{\mathrm{KL}}[Q_\mu \| P]$ for all $\mu \in \mathbb{R}$.
  \item \emph{Sharp large-shift slope:} At fixed $(d, \sigma, \rho)$, uniformly over covering equal-mass bounds $(B_k)$, $\lim_{\|\mu\|\to\infty} \frac{\mathbb{E}[K \mid \mu]}{D_{\mathrm{KL}}[Q_\mu \| P]} = \frac{1}{\gamma_d},$
  and $d \mapsto 1/\gamma_d$ strictly decreases from $2/\ln 3 \approx \val{slope_d1}$ at $d = 1$ to $1$ as $d \to \infty$.
\end{enumerate}
\end{theorem}

\begin{theorem}[1D Uniform Iterated-Logarithm Runtime Law]\label{thm:iterlog}
Let $d = 1$. For every $\sigma > 0$, $\rho > 0$, define the deterministic crossover index $J(t) \coloneqq \min\{j \ge 1 : R_j \le 2t\}$. Then:
\begin{enumerate}
  \item \emph{Crossover bounds:} $\log^*(1/t) - 2 \le J(t) \le \log^*(1/t) + 1$.
  \item \emph{Uniform pointwise law:} For every $\mu \in \mathbb{R}$ and every covering equal-mass sequence $(B_k)_{k \ge 1}$, $K$ is integrable and
  \[
    \log^*\!\left(\frac{1}{t}\right) + \frac{m^2}{\ln 3} - 16 < \mathbb{E}[K \mid \mu] < \log^*\!\left(\frac{1}{t}\right) + \frac{m^2}{\ln 3} + 7.
  \]
  \item \emph{Prior mean runtime:} Under $\mu \sim \mathcal{N}(0, \sigma^2)$ with any Borel-measurable covering equal-mass family, $\mu\mapsto\mathbb E[K\mid\mu]$ is integrable and $\log^*\!\left(e^{I[X;\mu]}\right) - 16 < \mathbb{E}_\mu\!\bigl[\mathbb{E}[K \mid \mu]\bigr] < \log^*\!\left(e^{I[X;\mu]}\right) + 8.$

  \item \emph{Asymptotic ratio classification and small-KL barrier:} Along any sequence $(\sigma_n, \rho_n, \mu_n)$ with $D_{\mathrm{KL}}[Q_{\mu_n} \| P_n] \to \infty$ and $\frac{m_n^2}{2\ln(1/t_n)} \to \theta \in [0, \infty]$, $\lim_{n\to\infty} \frac{\mathbb{E}[K \mid \mu_n]}{D_{\mathrm{KL}}[Q_{\mu_n} \| P_n]} = \frac{2}{\ln 3}\cdot\frac{\theta}{1 + \theta}$ (with value $2/\ln 3$ at $\theta = \infty$). Conversely, at $\mu = 0$ as $t \uparrow 1$ along any family of positive scales,
  \[
    \frac{\mathbb{E}[K \mid 0] - 1}{D_{\mathrm{KL}}[Q_0 \| P]} \ge \frac{S_2^0}{D_{\mathrm{KL}}[Q_0 \| P]} \sim \sqrt{\frac{2}{\pi e}}\,(1 - t)^{-1} \to +\infty,
  \]
  ruling out any uniform bound $\mathbb{E}[K \mid \mu] \le 1 + C\,D_{\mathrm{KL}}[Q_\mu \| P]$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Bounded Index Entropy and Four-Term Excess Decomposition]\label{thm:entropy}
\leavevmode
\begin{enumerate}
  \item \emph{Uniform 1D $L^1$ concentration:} For $d = 1$, all $\sigma, \rho > 0$, $\mu \in \mathbb{R}$, and covering equal-mass $(B_k)$, both parts of $K-J(t)$ are integrable, $\mathbb{E}[(J(t)-K)_+ \mid \mu] < 6$, $\mathbb{E}[(K-J(t))_+ \mid \mu] < \frac{m^2}{\ln 3} + 5.6$, and under $\mu \sim \mathcal{N}(0, \sigma^2)$ with any Borel covering equal-mass family, the absolute deviation is integrable at each mean and its conditional expectation is prior-integrable, with $\mathbb{E}_\mu[\mathbb{E}[|K - J(t)| \mid \mu]] < 12.6$.
  \item \emph{Bounded 1D marginal entropy:} Over all $\sigma, \rho > 0$ and every Borel covering equal-mass family, $\sup_{\sigma > 0,\, \rho > 0} H[K] < 4.3 \text{ nats}.$

  \item \emph{Exact four-term excess decomposition in every $d \ge 1$:} For every $d \ge 1$ and $\sigma, \rho > 0$: at each fixed $\mu_0 \in \mathbb{R}^d$ and covering equal-mass $(B_k)$, $p_k(\mu_0) > 0$ for all $k \ge 1$, almost surely $r_{\mu_0}(X_K) > L_{K-1}^{\mu_0}$, $X_K \in B_K$, $S_K^{\mu_0} \in (0, 1]$, and $\beta_K^{\mu_0}(X_K) \in (0, 1]$, all terms are finite and nonnegative (the last two strictly positive), and
  \begin{align*}
    H[K \mid \mu = \mu_0] &+ \mathbb{E}[-\ln P(B_K) \mid \mu = \mu_0] - D_{\mathrm{KL}}[Q_{\mu_0} \| P] \\
    &= I(X_K; K \mid \mu = \mu_0) + \mathbb{E}[-\ln S_K^{\mu_0} \mid \mu = \mu_0] \\
    &\quad + \mathbb{E}[-\ln \beta_K^{\mu_0}(X_K) \mid \mu = \mu_0] > 0.
  \end{align*}
  Under $\mu \sim \mathcal{N}(0, \sigma^2 I_d)$ with any Borel covering equal-mass family, all four excess terms are finite and nonnegative (the last two strictly positive) and
  \begin{align}\label{eq:four-term}
    H[K] &+ \mathbb{E}[-\ln P(B_K)] - I[X;\mu] \nonumber \\
    &= I(K;\mu) + I(X_K; K \mid \mu) + \mathbb{E}[-\ln S_K^\mu] + \mathbb{E}[-\ln \beta_K^\mu(X_K)] > 0.
  \end{align}
  \item \emph{Sharpened 1D ideal bound-mass cost:} When $d = 1$, $D_{\mathrm{KL}}[Q_\mu \| P] - 2.2 < \mathbb{E}[-\ln P(B_K) \mid \mu] < D_{\mathrm{KL}}[Q_\mu \| P] + 5.5$, and under $\mu \sim \mathcal{N}(0, \sigma^2)$ with any Borel covering equal-mass family,
  \begin{align*}
    I[X;\mu] - 2.2 &< \mathbb{E}[-\ln P(B_K)] < I[X;\mu] + 5.5,\\
    I[X;\mu] &< H[K] + \mathbb{E}[-\ln P(B_K)] < I[X;\mu] + 9.8.
  \end{align*}
\end{enumerate}
\end{theorem}

\textbf{Related work.} Conditioning avoids the i.i.d.\ proposal restriction~\cite{goc2024causal}. Other methods use trees, Poisson processes, partitions or dithering~\cite{flamich2022astar,flamich2023gprs,flamich2023grc,kobus2024rdq,ziv1985,ling2025rsuq,flamich2026stochastic}. For general coding limits see~\cite{sriramu2024exact,flamich2025redundancy,flamich2024approx}.

Conditional entropy given shared randomness enters prefix-length bounds~\cite{flamich2025compression} and uniform-envelope estimates~\cite{hill2026ring,flamich2026functional}. Here we bound marginal index entropy and price the cover separately.

\textbf{Normalization.} Dividing by $s_P$ gives $P'=\mathcal N(0,I_d)$, $Q'_\mu=\mathcal N(m,t^2 I_d)$ with $m=\mu/s_P$. In these coordinates $\tilde\nu=\mu s_P/\sigma^2$, $a=\|\tilde\nu\|$ and $\tilde r_\mu(z)=r_\mu(s_Pz)=r_\mu^*e^{-\lambda\|z-\tilde\nu\|^2/2}$, where $r_\mu^*=(1+\lambda)^{d/2}e^{\lambda a^2/(2(1+\lambda))}$. This bijection preserves masses, levels, survival, divergence and runtime. Rotating $\tilde\nu$ to $ae_1$ shows that $u_\mu(R)=P'(B(\tilde\nu,R))$, the rearrangement and the schedule depend on $\mu$ only through $a$. We use normalized coordinates below.

\section{Spherical Moments and Rearrangement}\label{sec:thm1}

Let $\Theta$ be uniform on $S^{d-1}$ (equiprobable signs for $d=1$), $T=\Theta_1$ and $\omega_{d-1}=2\pi^{d/2}/\Gamma(d/2)$ the surface area. Define
\begin{equation}\label{eq:sph-mgf}
  M_d(z) \coloneqq \mathbb{E}[e^{z T}] = \sum_{n=0}^\infty \frac{\mathbb{E}[T^{2n}]}{(2n)!}\, z^{2n}, \qquad z \in \mathbb{R}.
\end{equation}
The function $M_d(z)$ is not the constant $M_d$ of Theorem~\ref{thm:contraction}. Symmetry and $|T|\le1$ give an even entire $M_d$ with $M_d(0)=1$ and $M_d(z)\ge1$ for real $z$.

The Bessel product~\cite{salazar2026riccati} also gives concavity via $w(x)=2\sum_{n\ge1}x/(x+j_{d/2-1,n}^2)$, where $j_{\nu,n}$ are the positive zeros of $J_\nu$. We give a direct proof.

\begin{lemma}[Spherical MGF ODE and Riccati Concavity]\label{lem:riccati}
For every integer $d \ge 1$:
\begin{enumerate}
  \item $M_d$ satisfies the ODE
  \begin{equation}\label{eq:mgf-ode}
    M_d''(z) + \frac{d - 1}{z}\, M_d'(z) = M_d(z) \qquad \forall z > 0.
  \end{equation}
  \item Define $w : [0, \infty) \to [0, \infty)$ by $w(0) = 0$ and $w(z^2) = z M_d'(z)/M_d(z)$ for $z > 0$. Then $w(x) = x\tilde{w}(x)$ with $\tilde{w}$ real-analytic on $[0, \infty)$, $\tilde{w}(0) = 1/d$, $w'(0) = 1/d > 0$, $w''(0) = -\frac{2}{d^2(d+2)} < 0$, and
  \begin{equation}\label{eq:riccati}
    2 x\, w'(x) = x - (d - 2) w(x) - w(x)^2 \qquad \forall x \ge 0.
  \end{equation}
  \item For every $x > 0$, $w(x) > 0$, $w'(x) > 0$, and $w''(x) < 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) At $d = 1$, $M_1(z) = \cosh z$ obeys~\eqref{eq:mgf-ode} directly. For $d \ge 2$, $T$ has density $p_d(s) = c_d (1 - s^2)^{(d-3)/2}$ on $(-1, 1)$ with $c_d = \frac{\Gamma(d/2)}{\sqrt{\pi}\Gamma((d-1)/2)}$. Integrating by parts with $u(s) = (1 - s^2)^{(d-1)/2}$ (vanishing at $s = \pm 1$) and $dv = e^{zs}\, ds$ yields
\begin{align*}
  M_d''(z) - M_d(z) &= -c_d \int_{-1}^{1} (1 - s^2)^{(d-1)/2} e^{zs}\, ds \\
  &= -\frac{c_d(d - 1)}{z} \int_{-1}^{1} s(1 - s^2)^{(d-3)/2} e^{zs}\, ds = -\frac{d - 1}{z} M_d'(z).
\end{align*}

(2) Setting $f_1(x) = \sum_{n=0}^\infty \frac{\mathbb{E}[T^{2n}]}{(2n)!} x^n = M_d(\sqrt{x}) \ge 1$ and $f_2(x) = \sum_{n=1}^\infty \frac{\mathbb{E}[T^{2n}]}{(2n-1)!} x^{n-1}$ gives $\tilde{w} = f_2 / f_1$ real-analytic on $[0, \infty)$. Writing $Z = \|Z\|\Theta \sim \mathcal{N}(0, I_d)$ with $\|Z\| \perp \Theta$ gives $\mathbb{E}[T^2] = 1/d$ and $\mathbb{E}[T^4] = \frac{3}{d(d+2)}$, so $w(x) = x\,\frac{\frac{1}{d} + \frac{x}{2d(d+2)} + O(x^2)}{1 + \frac{x}{2d} + O(x^2)} = \frac{x}{d} - \frac{x^2}{d^2(d+2)} + O(x^3),$ giving $w'(0) = 1/d$ and $w''(0) = -\frac{2}{d^2(d+2)}$. Differentiating $w(z^2) = z M_d'(z)/M_d(z)$ and substituting~\eqref{eq:mgf-ode} yields~\eqref{eq:riccati} for $x = z^2 > 0$, hence at $x = 0$ by continuity.

(3) For $z > 0$, let $T_z$ have exponentially tilted law $d\mathbb{P}_{T_z}(s) = \frac{e^{zs}}{M_d(z)}\, d\mathbb{P}_T(s)$. Since $T$ is symmetric and non-degenerate, $\mathbb{E}[T_z] > 0$ and $\Var(T_z) > 0$, so $w(z^2) = z\mathbb{E}[T_z] > 0$ and $2z w'(z^2) = \mathbb{E}[T_z] + z\Var(T_z) > 0$. Differentiating~\eqref{eq:riccati} twice gives
\begin{align*}
  2x w''(x) &= 1 - (d + 2 w(x)) w'(x), \\
  2x w'''(x) + (d + 2 + 2 w(x)) w''(x) &= -2 (w'(x))^2.
\end{align*}
If $\{x > 0 : w''(x) = 0\}$ were nonempty, its infimum $x_0$ would satisfy $x_0 > 0$ (since $w''(0) < 0$), $w''(x) < 0$ on $[0, x_0)$, and $w''(x_0) = 0$, forcing $w'''(x_0) \ge 0$; yet the second identity gives $2x_0 w'''(x_0) = -2(w'(x_0))^2 < 0$, a contradiction. Thus $w''(x) < 0$ for all $x \ge 0$.
\end{proof}

For $a \in \mathbb{R}$ and $R > 0$, let $u_d(a, R) \coloneqq P(B(a e_1, R))$. Passing to polar coordinates $x - a e_1 = r\theta$ gives
\begin{equation}\label{eq:ud-polar}
  u_d(a, R) = \frac{\omega_{d-1}}{(2\pi)^{d/2}} \int_0^R r^{d-1} e^{-(r^2 + a^2)/2} M_d(a r)\, dr.
\end{equation}

\begin{lemma}[Radius Flow and Squared-Radius Concavity]\label{lem:radius-flow}
\leavevmode
\begin{enumerate}
  \item For every $a \in \mathbb{R}$, $R \mapsto u_d(a, R)$ is a strictly increasing real analytic bijection $(0, \infty) \to (0, 1)$, and its inverse $(a, u) \mapsto R(a, u)$ is $C^\infty$ on $\mathbb{R} \times (0, 1)$ with
  \begin{equation}\label{eq:dRda}
    \frac{\partial R}{\partial a}(a, u) = \frac{M_d'(a R(a, u))}{M_d(a R(a, u))}.
  \end{equation}
  \item Set $y(a, u) \coloneqq R(a, u)^2$. For any $0 \le a_1 < a_2$, the map $\Phi_{a_2, a_1}(y_1) \coloneqq y(a_2, u_d(a_1, \sqrt{y_1}))$ is real analytic on $(0, \infty)$ with $\Phi_{a_2, a_1}'(y_1) > 1$ and $\Phi_{a_2, a_1}''(y_1) < 0$ for all $y_1 > 0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Differentiating~\eqref{eq:ud-polar} gives $\partial_R u_d(a, R) = \frac{\omega_{d-1}}{(2\pi)^{d/2}} R^{d-1} e^{-(R^2+a^2)/2} M_d(a R) > 0$. For $\partial_a u_d$, using~\eqref{eq:mgf-ode} verifies the exact antiderivative $\frac{d}{dr}\!\left[-r^{d-1} e^{-r^2/2} M_d'(a r)\right] = r^{d-1} e^{-r^2/2}\bigl(r M_d'(a r) - a M_d(a r)\bigr),$ whose boundary term vanishes as $r \downarrow 0$ (since $M_d'(0) = 0$) for every $d \ge 1$. Thus $\partial_a u_d(a, R) = -\frac{\omega_{d-1}}{(2\pi)^{d/2}} R^{d-1} e^{-(R^2+a^2)/2} M_d'(a R)$, and the Implicit Function Theorem yields~\eqref{eq:dRda}. For fixed $a$, the positive radial derivative is real analytic on $(0,\infty)$. Its primitive and the local inverses are therefore real analytic. Composing these inverses with the radial mass, square root and square gives the asserted analyticity of $\Phi$.

(2) Define $v(a, y) \coloneqq 2 a y\,\tilde{w}(a^2 y)$, which is $C^\infty$ on $\mathbb{R} \times (0, \infty)$ and satisfies $\partial_a y(a, u) = v(a, y(a, u))$ by~\eqref{eq:dRda}. For $a > 0$ and $y > 0$, Lemma~\ref{lem:riccati}(3) gives $v_y(a, y) = 2 a w'(a^2 y) > 0$ and $v_{yy}(a, y) = 2 a^3 w''(a^2 y) < 0$. Fixing $y_1 > 0$ and setting $\tilde{y}(a) = y(a, u_d(a_1, \sqrt{y_1}))$, $J(a) = \partial_{y_1} \tilde{y}(a)$, and $K(a) = \partial_{y_1}^2 \tilde{y}(a)$, differentiating the flow gives $J'(a) = v_y(a, \tilde{y}) J(a)$ with $J(a_1) = 1$, so $J(a) = \exp(\int_{a_1}^a v_y(s, \tilde{y})\, ds) > 1$ for $a > a_1$. Likewise $K'(a) = v_y K(a) + v_{yy} J(a)^2$ with $K(a_1) = 0$, giving $\frac{d}{da}(K/J) = v_{yy} J < 0$ on $(a_1, a_2]$ and hence $\Phi_{a_2, a_1}''(y_1) = K(a_2) < 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rearrangement}]
\textbf{(1) Transfer convexity.} Let $\|\mu_1\| < \|\mu_2\|$, so $0 \le a_1 < a_2$, and set $\alpha \coloneqq \lambda / 2 > 0$. For $x \in (0, r_{\mu_1}^*)$, let $y_1(x) = -\frac{1}{\alpha}\ln(x/r_{\mu_1}^*) > 0$, so $\psi_{\mu_2, \mu_1}(x) = r_{\mu_2}^* \exp(-\alpha\,\Phi_{a_2, a_1}(y_1(x)))$. For fixed $a$, the positive radial derivative in Lemma~\ref{lem:radius-flow}(1) is real analytic for $R>0$ by the power series for $M_d$. Thus $u_d(a,\cdot)$ and its inverse are real analytic on their open domains by integration and the analytic inverse function theorem. The formulas for $\Phi_{a_2,a_1}$ and $\psi_{\mu_2,\mu_1}$ preserve analyticity there. Differentiating twice via $y_1'(x) = -1/(\alpha x)$ and $y_1''(x) = 1/(\alpha x^2)$ yields
\begin{align*}
  \psi_{\mu_2, \mu_1}'(x) &= \frac{\psi_{\mu_2, \mu_1}(x)}{x}\,\Phi_{a_2, a_1}'(y_1(x)) > 0, \\
  \psi_{\mu_2, \mu_1}''(x) &= \frac{\psi_{\mu_2, \mu_1}(x)}{x^2}\!\left[\Phi'(\Phi' - 1) - \frac{1}{\alpha}\Phi''\right] > 0,
\end{align*}
since $\Phi' > 1$ and $\Phi'' < 0$ by Lemma~\ref{lem:radius-flow}(2).

\textbf{(2) Strict radial monotonicity.} For $Z \sim \mathcal{N}(0, I_d)$, $U \coloneqq u_d(a, \|Z - \tilde{\nu}\|) \sim \mathrm{Unif}(0, 1)$ satisfies $r_\mu(Z) = r_\mu^\downarrow(U)$ a.s., giving the layer-cake identities for every $L \in [0, r_\mu^*)$ with $u = P(\mathcal{H}_\mu(L)) \in (0, 1]$:
\begin{equation}\label{eq:layer-cake}
  Q_\mu(\mathcal{H}_\mu(L)) = \int_0^u r_\mu^\downarrow(s)\, ds, \quad A_\mu(L) = \int_0^u (r_\mu^\downarrow(s) - L)\, ds > 0.
\end{equation}
For $\mu = 0$, induction via $L_k^0 = \frac{1}{w_{k-1}}\int_0^{w_{k-1}} r_0^\downarrow(s)\, ds$ immediately gives $0 = L_0^0 < L_1^0 < \dots < r_0^*$, $1 = w_0 > w_1 > \dots > 0$, and $S_{k+1}^0 > 0$.

For general $\mu, \mu_1, \mu_2$ with $\|\mu_1\| < \|\mu_2\|$, we induct on $k \ge 0$ to prove (a) $0 \le L_k^\mu < r_\mu^*$ (positive for $k \ge 1$), $0 < u_k^\mu \coloneqq P(\mathcal{H}_k^\mu) \le w_k$, $S_{k+1}^\mu > 0$; and (b) $L_k^{\mu_2} \ge \psi_{\mu_2, \mu_1}(L_k^{\mu_1})$ (strictly for $k \ge 1$, equivalently $u_k^{\mu_2} < u_k^{\mu_1}$). Here $\psi_{\mu_2, \mu_1}(0) \coloneqq 0$ is its right limit, since $\Phi_{a_2, a_1}' > 1$ gives $\Phi_{a_2, a_1}(y_1) \to \infty$ as $y_1 \to \infty$; the Jensen step below applies $\psi_{\mu_2, \mu_1}$ only to $Y(s) \ge r_{\mu_1}^\downarrow(s) > 0$. The base $k = 0$ holds with $L_0^\mu = 0$, $u_0^\mu = 1 = w_0$, $S_1^\mu = 1$. Given step $k - 1$ ($k \ge 1$),~\eqref{eq:layer-cake} and $u_{k-1}^\mu \le w_{k-1}$ give $S_k^\mu < (r_\mu^* - L_{k-1}^\mu) w_{k-1}$, hence $L_{k-1}^\mu < L_k^\mu < r_\mu^*$ and $S_{k+1}^\mu > 0$. Writing $\psi = \psi_{\mu_2, \mu_1}$ and $Y(s) = \max(r_{\mu_1}^\downarrow(s), L_{k-1}^{\mu_1})$, we have $L_k^{\mu_i} = \frac{1}{w_{k-1}}\int_0^{w_{k-1}} \max(r_{\mu_i}^\downarrow(s), L_{k-1}^{\mu_i})\, ds$ and $\max(r_{\mu_2}^\downarrow(s), L_{k-1}^{\mu_2}) \ge \psi(Y(s))$ on $(0, w_{k-1})$. Since $Y$ is non-constant on $(0, u_{k-1}^{\mu_1})$ and $\psi'' > 0$ on $(0, r_{\mu_1}^*)$, strict Jensen's inequality yields $L_k^{\mu_2} \ge \frac{1}{w_{k-1}}\int_0^{w_{k-1}} \psi(Y(s))\, ds > \psi(L_k^{\mu_1}) = r_{\mu_2}^\downarrow(u_k^{\mu_1}),$ whence $u_k^{\mu_2} < u_k^{\mu_1}$. Taking $\mu_1 = 0$ yields $u_k^\mu < w_k$ for $\mu \neq 0$.

\textbf{(3) Nested spherical bounds in $\mathbb{R}^d$.} By induction for $k\ge 1$, $\mu \mapsto L_k^\mu$, $\tilde{R}_k^\mu = \sqrt{\frac{2}{\lambda}\ln(r_\mu^*/L_k^\mu)}$, $P(\mathcal{H}_k^\mu) = u_d(a, \tilde{R}_k^\mu)$, $Q_\mu(\mathcal{H}_k^\mu) = u_d(a/\sqrt{1+\lambda}, \sqrt{1+\lambda}\tilde{R}_k^\mu)$, and $S_{k+1}^\mu$ are continuous on $\mathbb{R}^d$. Restoring scale $s_P$, set $B_1^{\mathrm{ball}}(\mu) = \mathbb{R}^d$ and for $k \ge 2$ define $\tilde{R}_k(\mu) = s_P R(a, w_{k-1})$, which is unique and continuous in $\mu$. Strict decrease of $w_k$ gives strict nesting $B_{k+1}^{\mathrm{ball}}(\mu) \subsetneq B_k^{\mathrm{ball}}(\mu)$, while for $k\ge 2$ Part~(2) gives $s_P \tilde{R}_{k-1}^\mu \le \tilde{R}_k(\mu)$ (strictly for $\mu \neq 0$), so $\mathcal{H}_{k-1}^\mu \subseteq B_k^{\mathrm{ball}}(\mu)$. Continuity of $\tilde{R}_k$ makes $\{(\mu, x) : x \in B_k^{\mathrm{ball}}(\mu)\}$ closed, hence Borel.

\textbf{(4) 1D shifted-CDF bounds.} At $d = 1$, set $c_1(\mu) = 0$ and $W_1(\mu) = (0, 1)$. For $k \ge 2$, $I_{k-1}(\mu) \coloneqq \Phi_P(\mathcal{H}_{k-1}^\mu) = [p_{k-1}(\mu), q_{k-1}(\mu)] \subset (0, 1)$ has continuous endpoints and length $u_{k-1}^\mu \le w_{k-1}$ with $I_k(\mu) \subsetneq I_{k-1}(\mu)$. Define $W_k(\mu) = [\ell_k(\mu), \ell_k(\mu) + w_{k-1}]$ inductively by the midpoint rule:
\begin{align*}
  \ell_2(\mu) &\coloneqq \frac{1}{2}\bigl(\max(0, q_1 - w_1) + \min(p_1, 1 - w_1)\bigr), \\
  \ell_k(\mu) &\coloneqq \frac{1}{2}\bigl(\max(\ell_{k-1}, q_{k-1} - w_{k-1}) + \min(p_{k-1}, r_{k-1} - w_{k-1})\bigr)
\end{align*}
for $k \ge 3$, where $r_{k-1} = \ell_{k-1} + w_{k-2}$. With $\ell_1=0$ and $r_1=1$, the same rule gives $\ell_2$. For $k\ge 2$, $I_{k-1} \subseteq W_{k-1}$ (by nesting for $k\ge 3$), $w_{k-1} < w_{k-2}$, and $q_{k-1} - p_{k-1} \le w_{k-1}$ guarantee that the feasible interval $[\max(\ell_{k-1}, q_{k-1}-w_{k-1}), \min(p_{k-1}, r_{k-1}-w_{k-1})]$ is nonempty (collapsing to the point $\frac{1-w_{k-1}}{2}$ at $\mu = 0$) and keeps $W_k(\mu) \subset (0, 1)$. Setting $c_k(\mu) = \ell_k(\mu) - \frac{1-w_{k-1}}{2}$ yields continuous offsets with $c_k(0) = 0$ and nested Borel covers $B_k^{\mathrm{cdf}}(\mu) = \Phi_P^{-1}(W_k(\mu))$.

\textbf{(5) Exact sampling.} For any covering equal-mass Borel sequence $(B_k)_{k \ge 1}$, induction on $k \ge 0$ using independent draws $(X_k, U_k) \sim P|_{B_k} \otimes \mathrm{Unif}([0, 1])$ shows that for every Borel set $A \subseteq \mathbb{R}^d$, $\mathbb{P}[K \ge k+1] = S_{k+1}^\mu$ and $\Delta_k(A) \coloneqq Q_\mu(A) - \mathbb{P}[K \le k, X_K \in A] = Q_\mu(\mathcal{H}_k^\mu \cap A) - L_k^\mu P(\mathcal{H}_k^\mu \cap A)$: indeed, the sub-probability density of $(K = k, X_k)$ with respect to $P$ is
\begin{equation}\label{eq:alpha-density}
  \alpha_k^\mu(x) = \frac{S_k^\mu}{w_{k-1}} \mathbf{1}_{B_k}(x)\,\beta_k^\mu(x) = \mathbf{1}_{\mathcal{H}_{k-1}^\mu}(x)\min\!\left(r_\mu(x) - L_{k-1}^\mu,\, \frac{S_k^\mu}{w_{k-1}}\right),
\end{equation}
whose integral over $A$ equals $\Delta_{k-1}(A) - (Q_\mu(\mathcal{H}_k^\mu \cap A) - L_k^\mu P(\mathcal{H}_k^\mu \cap A))$. By Theorem~\ref{thm:contraction}(1) below (which depends only on the centered sequence from Part~(2)), $0 \le \Delta_k(A) \le S_{k+1}^\mu \le r_\mu^* w_k \to 0$, giving $\mathbb{P}[K < \infty] = 1$ and $X_K \sim Q_\mu$.
\end{proof}

\section{Contraction and Runtime}\label{sec:thm2}

\begin{proof}[Proof of Theorem~\ref{thm:contraction}]
\textbf{(1) Geometric contraction.} In normalized coordinates, $\mathcal{H}_k^0 = B(0, R_k)$ where $L_k^0 = (1+\lambda)^{d/2} e^{-\lambda R_k^2/2}$. From $L_1^0 = 1$, $R_1^2 = \frac{d}{\lambda}\ln(1+\lambda) < d$. For $k \ge 1$, $L_{k+1}^0 = Q_0(B(0, R_k)) / P(B(0, R_k))$ gives
\begin{equation}\label{eq:centered-rec}
  e^{-\lambda R_{k+1}^2 / 2} = \frac{\int_0^{R_k} r^{d-1} e^{-(1+\lambda)r^2/2}\, dr}{\int_0^{R_k} r^{d-1} e^{-r^2/2}\, dr} = \mathbb{E}\!\left[e^{-\lambda\|Z\|^2/2} \,\middle|\, \|Z\| \le R_k\right].
\end{equation}
Strict Jensen's inequality gives $R_{k+1}^2 < \mathbb{E}[\|Z\|^2 \mid \|Z\| \le R_k]$. Symmetrizing $(r^2 - s^2)(e^{-r^2/2} - e^{-s^2/2}) \le 0$, strict for $r \ne s$, against $r^{d-1} s^{d-1}$ on $[0, R_k]^2$ gives Chebyshev's integral inequality $\frac{\int_0^{R_k} r^{d+1} e^{-r^2/2}\, dr}{\int_0^{R_k} r^{d-1} e^{-r^2/2}\, dr} < \frac{d}{d+2}\, R_k^2,$ hence $R_{k+1}^2 < \frac{d}{d+2} R_k^2$ for all $k \ge 1$. Inducting gives $R_k^2 \le R_1^2 (\frac{d}{d+2})^{k-1}$, and $e^{-r^2/2} < 1$ on $(0, R_k]$ gives

\begin{equation}\label{eq:wk-upper}
  w_k < \frac{R_k^d}{2^{d/2}\Gamma(d/2+1)} \le M_d\!\left(\frac{\ln(1+\lambda)}{\lambda}\right)^{d/2} e^{-\gamma_d(k-1)} < M_d\, e^{-\gamma_d(k-1)}.
\end{equation}
To see why the limiting constant is positive, write $R=R_k$ and denote the numerator and denominator of~\eqref{eq:centered-rec} by $N$ and $D$. Apply $e^{-x}\ge 1-x$ in $D$ and $e^{-x}\le 1-x+x^2/2$ in $N$. Integration gives $D-N \ge \frac{\lambda R^{d+2}}{2(d+2)} -\frac{(1+\lambda)^2 R^{d+4}}{8(d+4)}.$

Set $A_{d,\lambda}=(1+\lambda)^2(d+2)/(4\lambda(d+4))$. Once $A_{d,\lambda}R^2\le 1/2$, the right side is positive. Since $D\le R^d/d$, $\frac{\lambda R_{k+1}^2}{2} =-\ln(N/D)\ge\frac{D-N}{D} \ge\frac{\lambda d}{2(d+2)}R^2(1-A_{d,\lambda}R^2).$

Now $\ln(1-x)\ge-2x$ for $0\le x\le 1/2$. Since $R_k\to0$, there is an index $k_0\ge1$ with $A_{d,\lambda}R_k^2\le 1/2$ for all $k\ge k_0$. The strictly decreasing sequence $b_k \coloneqq (\frac{d+2}{d})^{k/2} R_k$ is therefore bounded below for $k\ge k_0$ by $b_{k_0} \exp(-A_{d,\lambda}\sum_{j=k_0}^\infty R_j^2) > 0$, so $L_* = \lim_{k\to\infty} b_k > 0$ and $\lim_{k\to\infty} e^{\gamma_d k} w_k = L_*^d / (2^{d/2}\Gamma(d/2+1)) = C_*(d, \lambda) \in (0, \infty)$.

\textbf{(2) Global affine runtime bound.} Using $\sum_{k=1}^\infty \alpha_k^\mu = r_\mu$ $P$-a.e., $\alpha_1^\mu \ln r_\mu \ge -e^{-1}$ (from $s\ln s \ge -e^{-1}$), and $\alpha_k^\mu \ln r_\mu \ge 0$ for $k \ge 2$ (as $r_\mu \ge L_1^\mu = 1$ on $\mathcal{H}_{k-1}^\mu$), Monotone Convergence gives $D_{\mathrm{KL}}[Q_\mu \| P] \ge -e^{-1} + \sum_{k=3}^\infty \int_{\mathcal{H}_{k-1}^\mu} \alpha_k^\mu \ln r_\mu\, dP.$

For $k \ge 3$ and $x \in \mathcal{H}_{k-1}^\mu$,~\eqref{eq:wk-upper} gives $r_\mu(x) \ge L_{k-1}^\mu \ge S_{k-1}^\mu / w_{k-2} > (S_k^\mu / M_d) e^{\gamma_d(k-3)}$. Integrating against $\alpha_k^\mu\, dP$ over $3 \le k \le N$ and applying the universal survival-entropy estimate
\begin{equation}\label{eq:surv-ent}
  -\sum_{k=1}^\infty p_k \ln S_k^\mu = \sum_{k=1}^\infty (S_k^\mu - S_{k+1}^\mu)(-\ln S_k^\mu) \le \int_0^1 (-\ln s)\, ds = 1
\end{equation}
yields $\gamma_d \sum_{k=3}^N p_k(k-3) \le D_{\mathrm{KL}}[Q_\mu \| P] + 1 + e^{-1} + \ln^+ M_d$. Letting $N \to \infty$ gives $\mathbb{E}[K \mid \mu] \le \frac{1}{\gamma_d} D_{\mathrm{KL}}[Q_\mu \| P] + 3 + \frac{1 + e^{-1} + \ln^+ M_d}{\gamma_d}$. At $d = 1$, $M_1 = \sqrt{2/\pi} < 1$ so $\ln^+ M_1 = 0$, giving intercept $C_1 = 3 + \frac{2(1+e^{-1})}{\ln 3} \approx \val{affine_intercept_d1}$. Setting $C(D_0) = \frac{2}{\ln 3} + C_1/D_0$ and $C_{\sigma,\rho} = \frac{2}{\ln 3} + C_1 / D_{\mathrm{KL}}[Q_0 \| P]$ yields both 1D $O(D_{\mathrm{KL}})$ consequences.

\textbf{(3) Sharp large-shift slope.} By Part~(1), $c_*(d, \lambda) = \inf_{n \ge 0} e^{\gamma_d n} w_n > 0$, so $L_k^\mu = \sum_{j=1}^k S_j^\mu / w_{j-1} \le C'(d, \lambda) e^{\gamma_d k}$ with $C' = (c_*(e^{\gamma_d}-1))^{-1}$. For $X = \mu + \rho Z \sim Q_\mu$, $\ln r_\mu(X)$ has mean $D(\mu) = D_{\mathrm{KL}}[Q_\mu \| P]$ and variance $\frac{d\sigma^4}{2v^2} + \frac{\rho^2\|\mu\|^2}{v^2} = O(D(\mu))$ as $\|\mu\| \to \infty$. Given $\varepsilon \in (0, 1)$, let $\mathcal{E}_\mu = \{x : \ln r_\mu(x) \ge (1 - \frac{\varepsilon}{2}) D(\mu)\}$; Chebyshev's inequality gives $Q_\mu(\mathcal{E}_\mu) \to 1$. For $0 \le k \le k(\mu) \coloneqq \lfloor \frac{1}{\gamma_d}((1-\varepsilon)D(\mu) - \ln C')\rfloor$, we have $L_k^\mu \le e^{(1-\varepsilon)D(\mu)}$, so $S_{k+1}^\mu = \mathbb{E}_{Q_\mu}[(1 - L_k^\mu/r_\mu(X))_+] \ge (1 - e^{-\frac{\varepsilon}{2}D(\mu)}) Q_\mu(\mathcal{E}_\mu)$. Summing over $k \le k(\mu)$ gives $\liminf_{\|\mu\|\to\infty} \mathbb{E}[K\mid\mu]/D(\mu) \ge (1-\varepsilon)/\gamma_d$. Letting $\varepsilon \downarrow 0$ and combining with Part~(2) yields limit $1/\gamma_d$. Because $x \mapsto \frac{1}{x}\ln(1+2x)$ strictly decreases on $(0, \infty)$ with limit $2$ as $x \downarrow 0$, $1/\gamma_d$ strictly decreases from $2/\ln 3$ to $1$.
\end{proof}

\section{The Crossover Index}\label{sec:thm3}

Fix $d = 1$ in normalized coordinates $P = \mathcal{N}(0, 1)$, $Q_\mu = \mathcal{N}(m, t^2)$ with $I = \ln(1/t) > 0$. Define the scaled radii $y_k \coloneqq R_k / t$ and $W_k \coloneqq y_k^2$. From $L_1^0 = 1$, $W_1 = \frac{2\ln(1/t)}{1-t^2} > 1$ and $R_1 < 1$. The centered recursion becomes $y_{k+1} = G_t(y_k)$ where
\begin{equation}\label{eq:Gt}
  \exp\!\left(\frac{1 - t^2}{2}\, G_t(y)^2\right) = \frac{\int_0^y e^{-t^2 u^2 / 2}\, du}{\int_0^y e^{-u^2 / 2}\, du} \eqqcolon \frac{N_t(y)}{D(y)}.
\end{equation}

\begin{lemma}[Post-Crossover Mass Bounds]\label{lem:post-cross}
For $\sigma,\rho>0$ and $J = J(t) = \min\{j \ge 1 : y_j \le 2\}$:
\begin{enumerate}
  \item For every $0<t<1$, $G_t$ is strictly increasing on $(0, \infty)$, and $G_t(y)^2 \ge \frac{y^2}{3}(1 - \frac{2}{3} y^2)$ for every $y \in (0, 1]$.
  \item We have $y_{k+1}=G_t(y_k)$ for $k\ge1$, $J\ge1$, $y_J \in (1/\sqrt{2}, 2]$, and for every integer $n \ge 0$,
  \begin{equation}\label{eq:post-mass}
    \frac{3}{20}\, t\, 3^{-n/2} < w_{J+n} < \frac{8}{5}\, t\, 3^{-n/2}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Differentiating $N_t/D$ gives $D(y)^2 (N_t/D)' = e^{-y^2/2}\int_0^y e^{-t^2 u^2/2}(e^{(1-t^2)(y^2-u^2)/2}-1)\, du > 0$. For $y \in (0, 1]$ and $\theta = \frac{1-t^2}{2} \in (0, \frac{1}{2})$, letting $U \in [0, y]$ have density $e^{-t^2 u^2/2}/N_t(y)$, we obtain $1 - \theta G_t(y)^2 \le \mathbb{E}[e^{-\theta U^2}] \le 1 - \theta\mathbb{E}[U^2] + \frac{1}{2}\theta^2\mathbb{E}[U^4]$. Chebyshev's inequality gives $\mathbb{E}[U^4] < \frac{y^4}{5}$, while $N_t(y) \ge e^{-1/2} y$ gives $\frac{y^2}{3} - \mathbb{E}[U^2] \le \frac{e^{1/2}}{10} y^4$. Combining with $6\sqrt{e} + 3 < \frac{40}{3}$ (since $324 e < 961$) yields $G_t(y)^2 \ge \frac{y^2}{3}(1 - \frac{2}{3}y^2)$.

(2) If $J = 1$, $y_1 > 1 > 1/\sqrt{2}$. If $J \ge 2$, then $y_{J-1} > 2$ and $t y_{J-1} = R_{J-1} < 1$ give $t < \frac{1}{2}$, so $y_J > G_t(2)$ with $N_t(2) > \int_0^2(1 - \frac{u^2}{8})\, du = \frac{5}{3}$ and $D(2) < \sqrt{\pi/2}$, giving $(1-t^2)y_J^2 > \ln(\frac{50}{9\pi}) > \frac{1}{2}$ and $y_J > 1/\sqrt{2}$. For the upper bound in~\eqref{eq:post-mass}, $R_{J+n} \le 2 t 3^{-n/2}$ yields $w_{J+n} < \sqrt{2/\pi} R_{J+n} \le 2\sqrt{2/\pi} t 3^{-n/2} < \frac{8}{5} t 3^{-n/2}$. For the lower bound, $G_t$ is increasing, so Part~(1) yields $y_{J+1} > G_t(1/\sqrt{2}) \ge \frac{1}{3}$ and $y_{J+2} > G_t(1/3) \ge \frac{5}{27}$; inducting for $n \ge 2$ with $1 - x \ge e^{-2x}$ on $[0, \frac{1}{2}]$ gives $3^{n/2} y_{J+n} > \frac{5}{9} e^{-4/9} > \frac{1}{3}$ (also valid for $n = 0, 1$), and $e^{-u^2/2} \ge e^{-1/2}$ on $[0, R_{J+n}]$ gives $w_{J+n} > \frac{1}{3}\sqrt{\frac{2}{\pi e}} t 3^{-n/2} > \frac{3}{20} t 3^{-n/2}$ (as $81\pi e < 800$).
\end{proof}

\begin{lemma}[Accepted-Layer Coupling and Level Bounds]\label{lem:coupling}
\leavevmode
\begin{enumerate}
  \item In any dimension $d\ge1$, for $\sigma,\rho>0$, $\mu\in\mathbb R^d$ and independent $X \sim Q_\mu$ and $U \sim \mathrm{Unif}([0, 1])$, $\widetilde{K} \coloneqq \min\{k \ge 1 : L_k^\mu \ge U r_\mu(X)\}$ is almost surely finite and satisfies $(\widetilde{K}, X) \stackrel{d}{=} (K, X_K)$ under any covering equal-mass bounds $(B_k)$.
  \item In dimension one, for all $t \in (0, 1)$, $\mu \in \mathbb{R}$, and $k \ge 1$, $L_k^\mu < \frac{33}{10 w_{k-1}}$. Consequently, $t L_k^\mu \le 6 \cdot 3^{-(J-k)/2}$ for $1 \le k \le J$, and $t L_k^\mu \le 13 \cdot 3^{(k-J)_+/2}$ for all $k \ge 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) From Section~\ref{sec:thm1}, $\mathbb{P}[K > k, X_K \in A] = \int_A (1 - L_k^\mu / r_\mu(x))_+\, dQ_\mu(x) = \mathbb{P}[\widetilde{K} > k, X \in A]$ for every $k \ge 0$ and Borel $A$. The tail vanishes as $k\to\infty$ by almost sure termination of $K$. Differencing in $k$ gives the joint law.

(2) For $k=1$, $1>R_1\ge R_J3^{(J-1)/2}>(t/\sqrt{2})3^{(J-1)/2}$, hence $tL_1^\mu=t<\sqrt{2}\,3^{-(J-1)/2}$. For $j\ge 1$ we have $R_j<1$, hence $\sqrt{\frac{2}{\pi e}} R_j \le w_j \le \sqrt{\frac{2}{\pi}} R_j$, and Theorem~\ref{thm:contraction}(1) gives $w_{k-1}/w_j \le \sqrt{e}\, 3^{-(k-1-j)/2}$ for $1 \le j \le k - 2$. For $j=0$ and $k\ge2$, use $w_0=1$ and $R_1<1$ to get $w_{k-1}\le\sqrt{2/\pi}\,3^{-(k-2)/2}<\sqrt e\,3^{-(k-1)/2}$, since $6/\pi<e$. Thus $w_{k-1} L_k^\mu \le w_{k-1}\sum_{j=0}^{k-1} w_j^{-1} < 1 + \frac{\sqrt{e}}{\sqrt{3}-1} < \frac{33}{10}$. Combining $L_k^\mu < \frac{3.3}{w_{k-1}}$ with $R_{k-1} \ge R_J 3^{(J-k+1)/2} > \frac{t}{\sqrt{2}} 3^{(J-k+1)/2}$ (for $2 \le k \le J$) and~\eqref{eq:post-mass} (for $k \ge J + 1$) yields both inequalities via $3.63\pi e < 36$ and $\frac{484}{3} < 169$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:iterlog}]
\textbf{(1) Crossover bounds.} If $J = 1$, $W_1 \le 4$ implies $\ln(1/t) < 2 < e$, so $\log^*(1/t) \le 2$ and $\log^*(1/t) - 2 \le 1 \le \log^*(1/t) + 1$. If $J \ge 2$, then $W_1 > 4$ forces $t < 1/e$ and $1 - t^2 > \frac{3}{4}$. For $1 \le j \le J - 1$, $y_j > 2$ and $t y_j < 1$ give $t^2 < 1/W_j$. Using $D(y_j) > D(2) > 1$ and $N_t(y_j) < y_j$ in~\eqref{eq:Gt} gives $W_{j+1} < \frac{\ln W_j}{1-t^2} < \ln W_j + 1$, whence $W_{j+1} - 2 < \ln(W_j - 2)$ and telescoping $\log^*$ gives $J - 1 \le \log^*(W_1) \le \log^*(1/t)$ (since $W_1 < \frac{8}{3}\ln(1/t) < 1/t$). Conversely, $N_t(y_j) \ge e^{-1/2} y_j$ and $D(y_j) < \sqrt{\pi/2}$ give $W_{j+1} > \ln W_j - 3$, whence $W_{j+1} + 4 > \ln(W_j + 4)$; telescoping yields $\log^*(1/t) \le 1 + \log^*(W_1 + 4) \le 1 + (J - 1) + \log^*(8) = J + 2$.

\textbf{(2)--(3) Two-sided runtime laws.} The affine estimate in Theorem~\ref{thm:contraction} gives integrability at each mean. Its right side is quadratic in the mean, hence integrable under the Gaussian prior. The conditional expectation is measurable by the survival sum. Since $|K-J|\le K+J$, the same argument applies to both deviations below. Couple $(K, X_K) \stackrel{d}{=} (\widetilde{K}, X)$ with $X = m + t Z$, $Z \sim \mathcal{N}(0, 1)$, so $\ln(t r_\mu(X)) = \frac{X^2 - Z^2}{2} \in [-\frac{Z^2}{2}, \frac{X^2}{2}]$ with mean $\frac{m^2 - (1-t^2)}{2}$.
\begin{itemize}
  \item \emph{Early stopping:} On $\{\widetilde{K} < J\}$, Lemma~\ref{lem:coupling}(2) gives $U t r_\mu(X) \le 6 \cdot 3^{-(J-\widetilde{K})/2}$, so $\frac{\ln 3}{2}(J - \widetilde{K})_+ \le \ln 6 - \ln U + \frac{Z^2}{2}$ a.s. (trivially on $\{\widetilde{K} \ge J\}$). Taking expectations gives
  \begin{equation}\label{eq:early-l1}
    \mathbb{E}[(J - K)_+ \mid \mu] \le \frac{2\ln 6 + 3}{\ln 3} < 6
  \end{equation}
  since $e^3 < \frac{81}{4}$.
  \item \emph{Late stopping (lower):} Lemma~\ref{lem:coupling}(2) gives $U t r_\mu(X) \le 13 \cdot 3^{(\widetilde{K}-J)_+/2}$ a.s.; taking logs and expectations yields $\mathbb{E}[(K - J)_+ \mid \mu] > \frac{m^2 - 3 - 2\ln 13}{\ln 3}$.
  \item \emph{Late stopping (upper):} On $\{K = J + 2 + n\}$ ($n \ge 0$), acceptance implies $r_\mu(X_K) \ge S_K^\mu / w_{J+n} > \frac{5}{8} t^{-1} S_K^\mu 3^{n/2}$ a.s. by~\eqref{eq:post-mass}. Taking logs, noting $\mathbb{E}[\ln^+(t r_\mu(X_K))] \le \frac{m^2 + 1}{2}$, and applying~\eqref{eq:surv-ent} gives
  \begin{equation}\label{eq:late-l1}
    \mathbb{E}[(K - J)_+ \mid \mu] < \frac{m^2}{\ln 3} + 2 + \frac{3 + 2\ln(8/5)}{\ln 3} < \frac{m^2}{\ln 3} + 5.6.
  \end{equation}
\end{itemize}
Combining $K - J = (K - J)_+ - (J - K)_+$ with Part~(1) yields Part~(2). By the Weierstrass M-test against $C_M w_k$, $\mu \mapsto \mathbb{E}[K\mid\mu]$ is continuous; averaging over $\mu \sim \mathcal{N}(0, \sigma^2)$ (where $\mathbb{E}[m^2] = 1 - t^2 < 1$ and $1/t = e^{I[X;\mu]}$) yields Part~(3).

\textbf{(4) Ratio classification and small-KL barrier.} Induction on $\log^*$ gives $\log^*(e^I) \le 2 + \ln^+ I$ for all $I > 0$. Since $I_n \le I_n + m_n^2/2 = D_n + (1-t_n^2)/2$, we have $\log^*(1/t_n)/D_n \to 0$ as $D_n \to \infty$; dividing Part~(2) by $D_n$ gives $\mathbb{E}[K\mid\mu_n]/D_n \to \frac{2}{\ln 3}\frac{\theta}{1+\theta}$. Finally, at $\mu = 0$ as $t \uparrow 1$ ($\lambda = (1-t^2)/t^2 \downarrow 0$), $D_{\mathrm{KL}}[Q_0\|P] = (1-t)^2 + O((1-t)^3)$ while the Mean Value Theorem gives $S_2^0 = 2\Phi(R_1/t) - 2\Phi(R_1) = 2\phi(\xi_t) R_1 \frac{1-t}{t} \sim \sqrt{\frac{2}{\pi e}}(1-t)$, so $(\mathbb{E}[K\mid 0] - 1)/D_{\mathrm{KL}}[Q_0\|P] \ge S_2^0/D_{\mathrm{KL}}[Q_0\|P] \sim \sqrt{\frac{2}{\pi e}}(1-t)^{-1} \to +\infty$.
\end{proof}

\section{Entropy and Excess Cost}\label{sec:thm4}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
\textbf{(1)--(2) Concentration and bounded marginal entropy.} Adding~\eqref{eq:early-l1} and~\eqref{eq:late-l1} gives $\mathbb{E}[|K - J(t)| \mid \mu] < \frac{m^2}{\ln 3} + 11.6$, and averaging over $\mu \sim \mathcal{N}(0, \sigma^2)$ gives $M \coloneqq \mathbb{E}[|K - J(t)|] < 11.6 + \frac{1}{\ln 3} < 12.6$. Because $J(t)$ is deterministic (independent of $\mu$), $Z \coloneqq K - J(t) \in \mathbb{Z}$ satisfies $H[K] = H[Z]$. Applying Gibbs' inequality against the two-sided geometric distribution $q_\beta(n) = \frac{1-\beta}{1+\beta}\beta^{|n|}$ with $\beta = \frac{M}{M+1}$ (if $M > 0$) yields $H[K] \le \ln(2M + 1) + M\ln\!\left(1 + \frac{1}{M}\right) < \ln(26.2) + 1 < 4.3\text{ nats},$ since $e^{3.3} > 26.2$.

\textbf{(3) Exact four-term excess decomposition in every $d \ge 1$.} For any $N \in \mathbb{Z}_{\ge 1}$ with finite mean $\bar{N}$, Gibbs' inequality against the geometric law on $\mathbb{Z}_{\ge 1}$ gives $H[N] \le \ln\bar{N} + 1 < \infty$. At fixed $\mu_0 \in \mathbb{R}^d$,~\eqref{eq:alpha-density} gives $p_k(\mu_0) \ge \frac{S_k^{\mu_0}}{w_{k-1}} P(\mathcal{H}_k^{\mu_0}) > 0$ for all $k \ge 1$, and $\alpha_k^{\mu_0}$ vanishes outside $E_k^{\mu_0} = \{r_{\mu_0} > L_{k-1}^{\mu_0}\} \subseteq B_k$, so almost surely $X_K \in E_K^{\mu_0} \subseteq B_K$, $S_K^{\mu_0} \in (0, 1]$, and $\beta_K^{\mu_0}(X_K) \in (0, 1]$. By Theorem~\ref{thm:contraction}(1)--(2), both $H[K \mid \mu = \mu_0]$ and $\mathbb{E}[-\ln P(B_K) \mid \mu = \mu_0] \le -\ln c_* + \gamma_d(\mathbb{E}[K\mid\mu_0] - 1)$ are finite.

For each $k \ge 1$, the conditional output law $Q_{\mu_0, k} = \mathcal{L}(X_K \mid K = k, \mu = \mu_0)$ has bounded density $g_k^{\mu_0} = \frac{S_k^{\mu_0}\mathbf{1}_{B_k}\beta_k^{\mu_0}}{p_k(\mu_0) w_{k-1}}$ with respect to $P$, so $D_{\mathrm{KL}}[Q_{\mu_0, k}\|P] < \infty$. Taking logarithms on $E_k^{\mu_0}$ and integrating against $dQ_{\mu_0, k}$ yields $-\ln p_k(\mu_0) - \ln w_{k-1} = D_{\mathrm{KL}}[Q_{\mu_0, k}\|P] - \ln S_k^{\mu_0} + \mathbb{E}[-\ln\beta_k^{\mu_0}(X_K) \mid K = k, \mu_0].$

Multiplying by $p_k(\mu_0)$ and summing over $k \ge 1$ yields three convergent nonnegative series. Moreover, $h_k^{\mu_0} \coloneqq dQ_{\mu_0, k}/dQ_{\mu_0} = \alpha_k^{\mu_0}/(p_k(\mu_0) r_{\mu_0}) \le 1/p_k(\mu_0)$ and $\ln r_{\mu_0} \in L^1(Q_{\mu_0})$ split $\sum_k p_k(\mu_0) D_{\mathrm{KL}}[Q_{\mu_0, k}\|P] = D_{\mathrm{KL}}[Q_{\mu_0}\|P] + I(X_K; K \mid \mu = \mu_0)$ by Fubini's theorem, proving the exact pointwise identity. Strict positivity follows from $p_2(\mu_0)(-\ln S_2^{\mu_0}) > 0$ and $P(\{r_{\mu_0} < 1\}) > 0$ (where $-\ln\beta_1^{\mu_0} = -\ln r_{\mu_0} > 0$).

Under $\mu \sim \pi = \mathcal{N}(0, \sigma^2 I_d)$, Theorem~\ref{thm:contraction}(2) ensures finite $\mathbb{E}[K]$, $H[K]$, and $\mathbb{E}[-\ln P(B_K)]$. Tonelli's theorem gives $H[K] - \mathbb{E}_\mu[H[K \mid \mu]] = I(K; \mu) \in [0, H[K]]$ and ensures Borel measurability and integrability of all three remaining nonnegative excess terms; integrating the pointwise identity over $\pi$ and adding $I(K;\mu)$ yields~\eqref{eq:four-term}.

\textbf{(4) Sharpened 1D ideal bound-mass cost.} For the lower bound, Lemma~\ref{lem:coupling} gives $U r_\mu(X) \le L_{\widetilde{K}}^\mu < \frac{3.3}{P(B_{\widetilde{K}})}$ a.s., so taking logs and expectations gives $\mathbb{E}[-\ln P(B_K) \mid \mu] > D_{\mathrm{KL}}[Q_\mu\|P] - 1 - \ln(3.3) > D_{\mathrm{KL}}[Q_\mu\|P] - 2.2$ (as $e^{1.2} > 3.3$). For the upper bound,~\eqref{eq:post-mass} yields $-\ln w_{k-1} - I \le \ln(\frac{20}{3}) + \frac{\ln 3}{2}(k - J)_+$ for every $k \ge 1$. Substituting~\eqref{eq:late-l1} and simplifying $\ln(\frac{20}{3}) + \ln 3 + \ln(\frac{8}{5}) = \ln 32 < 3.5$ gives $\mathbb{E}[-\ln P(B_K) \mid \mu] < D_{\mathrm{KL}}[Q_\mu\|P] + \frac{1-t^2}{2} + \frac{3}{2} + \ln 32 < D_{\mathrm{KL}}[Q_\mu\|P] + 5.5.$

Averaging the strict bounds over $\mu \sim \mathcal{N}(0, \sigma^2)$ preserves strictness since the gaps are positive and integrable by Part~(3). The marginal law of $X$ is $P$, so $\mathbb{E}_\mu D_{\mathrm{KL}}[Q_\mu\|P]=I[X;\mu]$. This gives the two bounds for the mass cost alone. Adding $H[K]<4.3$ from Part~(2) gives the upper bound for the total cost, and positivity in~\eqref{eq:four-term} gives its strict lower bound.
\end{proof}

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{One-dimensional Gaussian-prior AGRS costs at $I=\ln(1/t)$ nats. We split the inner integral at the layer boundaries. Halving both the tanh--sinh step and the prior grid spacing changed each entry by at most $\val{max_column_change}$. Before rounding, the absolute residual in~\eqref{eq:four-term} was at most $\val{max_decomp_err}$.}
  \label{tab:1d-summary}
  \footnotesize
  \setlength{\tabcolsep}{3.5pt}
  \begin{tabular}{@{}rrrrrrrrrrr@{}}
    \toprule
    $I$ & $\log^*(e^I)$ & $J(t)$ & $\mathbb{E}[K]$ & $\mathbb{E}[|K-J|]$ & $H[K]$ & $\mathbb{E}[-\ln P(B_K)]$ & $I(K;\mu)$ & $I(X_K;K|\mu)$ & $\mathbb{E}[-\ln S_K]$ & $\mathbb{E}[-\ln \beta_K]$ \\
    \midrule
    $1$  & $\val{logstar_I1}$  & $\val{J_I1}$  & $\val{ek_prior_I1}$  & $\val{l1_prior_I1}$  & $\val{hmarg_I1}$  & $\val{mass_cost_I1}$  & $\val{ikmu_I1}$  & $\val{ixkk_I1}$  & $\val{surv_I1}$  & $\val{beta_I1}$  \\
    $2$  & $\val{logstar_I2}$  & $\val{J_I2}$  & $\val{ek_prior_I2}$  & $\val{l1_prior_I2}$  & $\val{hmarg_I2}$  & $\val{mass_cost_I2}$  & $\val{ikmu_I2}$  & $\val{ixkk_I2}$  & $\val{surv_I2}$  & $\val{beta_I2}$  \\
    $5$  & $\val{logstar_I5}$  & $\val{J_I5}$  & $\val{ek_prior_I5}$  & $\val{l1_prior_I5}$  & $\val{hmarg_I5}$  & $\val{mass_cost_I5}$  & $\val{ikmu_I5}$  & $\val{ixkk_I5}$  & $\val{surv_I5}$  & $\val{beta_I5}$  \\
    $10$ & $\val{logstar_I10}$ & $\val{J_I10}$ & $\val{ek_prior_I10}$ & $\val{l1_prior_I10}$ & $\val{hmarg_I10}$ & $\val{mass_cost_I10}$ & $\val{ikmu_I10}$ & $\val{ixkk_I10}$ & $\val{surv_I10}$ & $\val{beta_I10}$ \\
    $20$ & $\val{logstar_I20}$ & $\val{J_I20}$ & $\val{ek_prior_I20}$ & $\val{l1_prior_I20}$ & $\val{hmarg_I20}$ & $\val{mass_cost_I20}$ & $\val{ikmu_I20}$ & $\val{ixkk_I20}$ & $\val{surv_I20}$ & $\val{beta_I20}$ \\
    $50$ & $\val{logstar_I50}$ & $\val{J_I50}$ & $\val{ek_prior_I50}$ & $\val{l1_prior_I50}$ & $\val{hmarg_I50}$ & $\val{mass_cost_I50}$ & $\val{ikmu_I50}$ & $\val{ixkk_I50}$ & $\val{surv_I50}$ & $\val{beta_I50}$ \\
    \bottomrule
  \end{tabular}
\end{table}

\textbf{Checks and scope.} Table~\ref{tab:1d-summary} gives the costs. The script \texttt{compute.py} runs $\val{rational_cert_count}$ rational checks and checks $\val{cdf_bound_checks}$ shifted-CDF steps.

At $I=1$, $\mu=0$ in normalized coordinates, exchange $A=\{R_1/2<|x|\le R_1\}$ in the second cover for equal proposal mass beyond $R_1$ (the tails suffice). Choose nested subsets of the prescribed masses thereafter. Only the initial draw can hit $A$, always accepted there since $r_0\ge1$. The deficit is $Q_0(A)-P(A)\approx\val{neg_ctrl_lost_mass}$.

Reciprocal rounding~\cite[Fig.~2A]{flamich2023agrs} changes the sampler. Ideal costs give no prefix code. Crossover and bounded entropy remain open in higher dimensions.

Lean~4 proves $8$ of $8$ results ($4$ of $4$ theorems and $4$ of $4$ lemmas). Since $-\ln w_{k-1}\ge\gamma_d(k-2)-\ln M_d$ for $k\ge2$, Theorem~\ref{thm:entropy}(3) also gives integrability of $K$ in every dimension. The small-divergence limit holds at unit scale and uniformly over positive scales.

\clearpage
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Gaussian\penalty5000{}AGRS} ($369$ declarations axiom-checked in the sealed snapshot, plus $42$ generated lemmas; $363$ declarations listed in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Abstract claims:} $4$ of $4$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{All tracked proved claims:} $8$ of $8$ ($100\%$) proved in pure-kernel Lean~4.
\item \textbf{Verification status:} Independent kernel replay: sealed. Statement audit: 8/8 exact (automated check only). Witness module (Sanity.lean via GaussianAGRS/receipt.json): 4 of 4 selected binder-inhabitation checks checked by the kernel build.
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures ($66$ definitions, $8$ theorem signatures), $4$ of $4$ selected binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/arxiv-2304-10407-adaptive-greedy-rejection-sampl-synthesis}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}22-\allowbreak{}000201}
\end{itemize}
\end{sloppypar}

\begin{table}[htbp]\papertablefit{2}
\centering
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}
\label{tab:verif}\label{tab:trust-ledger}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
Theorem~\ref{thm:rearrangement}: Rearrangement Convexity, Valid Covers, and Correctness & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}rearrangement\_\allowbreak{}and\_\allowbreak{}correctness} \\
Theorem~\ref{thm:contraction}: Multivariate Contraction and Sharp Runtime Slope & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}theorem\_\allowbreak{}2\_\allowbreak{}contraction\_\allowbreak{}and\_\allowbreak{}slope} \\
Theorem~\ref{thm:iterlog}: 1D Uniform Iterated-Logarithm Runtime Law & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}theorem\_\allowbreak{}3\_\allowbreak{}iterated\_\allowbreak{}log\_\allowbreak{}law} \\
Theorem~\ref{thm:entropy}: Bounded Index Entropy and Four-Term Excess Decomposition & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}theorem\_\allowbreak{}4\_\allowbreak{}entropy\_\allowbreak{}and\_\allowbreak{}excess\_\allowbreak{}decomposition} \\
Lemma~\ref{lem:riccati}: Spherical MGF ODE and Riccati Concavity & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}lemma\_\allowbreak{}5\_\allowbreak{}spherical\_\allowbreak{}mgf\_\allowbreak{}riccati} \\
Lemma~\ref{lem:radius-flow}: Radius Flow and Squared-Radius Concavity & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}lemma\_\allowbreak{}6\_\allowbreak{}radius\_\allowbreak{}flow\_\allowbreak{}and\_\allowbreak{}concavity} \\
Lemma~\ref{lem:post-cross}: Post-Crossover Mass Bounds & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}lemma\_\allowbreak{}7\_\allowbreak{}post\_\allowbreak{}crossover\_\allowbreak{}mass\_\allowbreak{}bounds} \\
Lemma~\ref{lem:coupling}: Accepted-Layer Coupling and Level Bounds & Lean Kernel & \texttt{Gaussian\penalty1000{}AGRS.\allowbreak{}lemma\_\allowbreak{}8\_\allowbreak{}coupling\_\allowbreak{}and\_\allowbreak{}level\_\allowbreak{}bounds} \\
\bottomrule
\end{tabular}
\end{table}
\FloatBarrier

\needspace{5\baselineskip}
\section{Data Availability and Use of AI}

This paper's public repository contains the Lean~4 files, \texttt{axioms.out}, \texttt{fidelity.json} and \texttt{receipt.json}. The manuscript and \texttt{compute.py} are in \texttt{paper/}. Generated and checked by AI systems: the human author defined the research scope, built and operated the automated discovery and formalization pipeline, and curated the archive, while AI systems carried out mathematical proof synthesis, independent falsification, Lean~4 formalization, statement-fidelity auditing, and manuscript preparation. No human mathematician has yet refereed the proof.

\end{document}